\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\usepackage{esint,bm,mathrsfs}

\title[Weighted Complete Sequences]{Supremum Bounds for Weighted Complete Sequences}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Supremum Bounds for Weighted Complete Sequences},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
We prove Conjecture 3.1 of Balazs, Corso and Stoeva. For every complete sequence $(f_n)$ in a separable Hilbert space and every $A>0$, finite weights above any prescribed positive lower limits can be chosen so that $\sup_n w_n|\langle x,f_n\rangle|\ge\sqrt A\|x\|$ for all $x$, allowing an infinite supremum. On the domain of bounded weighted coefficients there is an absolute reconstruction with synthesis vectors of total norm at most $A^{-1/2}$.
\end{abstract}
\maketitle
\section{Introduction}

A sequence $(f_n)_{n\ge1}$ in a real or complex Hilbert space $H$ is complete if its closed linear span is $H$. Completeness of a countable sequence implies separability of $H$ by restricting the coefficients in finite linear combinations to $\mathbb Q$ or $\mathbb Q+i\mathbb Q$, respectively. Balazs, Corso and Stoeva \cite[Conjecture 3.1]{BCS} asked whether positive weights can turn every such sequence into a lower semi-frame with a prescribed bound, that is,
\begin{equation}\label{semi}
 A\|x\|^2\le\sum_{n\ge1}w_n^2|\langle x,f_n\rangle|^2\qquad(x\in H).
\end{equation}
The sum may diverge. In particular the formulation does not require the weighted analysis operator to be densely defined.

Several routes to \eqref{semi} are already available. The reproducing pair method and the reduction involving the domain of analysis appear in \cite[Proposition 3.3, Corollary 3.5 and Theorem 3.9]{BCS}. Zikkos \cite{Z} treats the Gaussian Gabor system at critical density and the case of a complete minimal subsystem. An arbitrary sequence may have no distinguished biorthogonal family. Our proof uses only what can be approximated after successively deleting initial segments.

\begin{theorem}\label{main}
Suppose $(f_n)$ is complete in $H$, $A>0$ and $0<\eta_n<\infty$. There are finite $w_n\ge\eta_n$ and vectors $u_n$ satisfying
\begin{align}
 \sup_n w_n|\langle x,f_n\rangle|&\ge\sqrt A\|x\|\quad(x\in H),\label{sup}\\
 \sum_n\|u_n\|&\le A^{-1/2},\qquad
 x=\sum_n w_n\langle x,f_n\rangle u_n\quad(x\in D_\infty),\label{rec}
\end{align}
where $D_\infty=\{x:\sup_n w_n|\langle x,f_n\rangle|<\infty\}$. The series in \eqref{rec} converges absolutely in norm.
\end{theorem}
We use inner products linear in the first argument. For each $0<p<\infty$, the extended $\ell^p$ quasi-norm dominates the supremum by retaining one summand at a time. Thus a single choice works simultaneously for all these exponents, including $p=2$ in \eqref{semi}. Conversely, any of these lower estimates forces completeness by testing vectors orthogonal to all the $f_n$.

\section{An orthonormal basis adapted to the tails}
Define
\[
 H_n=\overline{\operatorname{span}}\{f_j:j\ge n\},\qquad
 H_\infty=\bigcap_{n\ge1}H_n,\qquad E_n=H_n\ominus H_{n+1}.
\]
\begin{lemma}
There is an orthonormal basis $(b_k)_{k\in I}$ of $H$ with positive integer labels $s(k)$ such that $b_k\in H_{s(k)}$ and at most two basis vectors have any one label.
\end{lemma}
\begin{proof}
Let $P$ be the orthogonal projection onto $H_{n+1}^\perp$. We claim that
\[
 P^{-1}(\operatorname{span}\{Pf_n\})
 =H_{n+1}+\operatorname{span}\{f_n\}.
\]
In fact, $Px=\alpha Pf_n$ holds precisely when $x-\alpha f_n\in\ker P=H_{n+1}$. This also covers $Pf_n=0$, when the inverse image is simply $H_{n+1}$. The subspace $\operatorname{span}\{Pf_n\}$ is finite dimensional and closed, so its inverse image under the continuous map $P$ is closed. That inverse image contains $f_j$ for every $j\ge n$, whence it contains $H_n$. Conversely, both summands on the right are contained in $H_n$. This proves equality with $H_n$.

Applying $P$ gives $P(H_n)=\operatorname{span}\{Pf_n\}$. For $x\in H_n$, its projection onto $H_{n+1}$ belongs to $H_n$, so the difference $Px$ belongs to $E_n$. Conversely $P$ fixes every vector of $E_n$. Hence $E_n=P(H_n)$ has dimension at most one.

For $m>n$ we have $E_m\subset H_{n+1}$, so the defects are mutually orthogonal. Iterating $H_n=E_n\oplus H_{n+1}$ gives
\[
 H=E_1\oplus\cdots\oplus E_N\oplus H_{N+1}.
\]
A vector orthogonal to every $E_n$ consequently belongs to every $H_{N+1}$. The converse follows from $H_\infty\subset H_{n+1}$. Hence the orthogonal complement of the closed sum of the defects is precisely $H_\infty$.

Choose one unit vector with label $n$ from every nonzero $E_n$. Enumerate an orthonormal basis of $H_\infty$ and give its $m$th vector label $m$. The latter assignment is possible since every such vector belongs to every tail. Thus a label $m$ can occur once from $E_m$ and once from $H_\infty$. In particular
\begin{equation}\label{count}
 \#\{k\in I:s(k)\le n\}
 =\sum_{m=1}^n\#\{k\in I:s(k)=m\}\le 2n .
\end{equation}
The construction includes finite and empty bases.
\end{proof}

\section{Finite approximations and an invertible analysis map}
Fix $0<\delta<1$. By the definition of the closed tails choose finite sets $F_k\subset\{s(k),s(k)+1,\ldots\}$ and scalars $c_{kn}$ such that
\[
 g_k=\sum_{n\in F_k}c_{kn}f_n,\qquad
 \|g_k-b_k\|\le\delta 2^{-s(k)}.
\]
Set $c_{kn}=0$ elsewhere. For fixed $n$ only rows with $s(k)\le n$ can use $f_n$. More precisely,
\[
 \{k:c_{kn}\ne0\}\subset\{k:n\in F_k\}\subset\{k:s(k)\le n\}.
\]
By \eqref{count}, column $n$ has at most $2n$ nonzero entries. The row and column restrictions serve different purposes. A finite row lets us evaluate a coefficient against $g_k$ by a finite sum. A finite column lets us choose a single finite weight for $f_n$ even if the approximation coefficients are very large. At the same time
\[
 \sum_{k\in I}\|g_k-b_k\|^2\le 2\delta^2\sum_{m\ge1}4^{-m}=2\delta^2/3.
\]
Let $Jx=(\langle x,b_k\rangle)_k$ and $Ux=(\langle x,g_k\rangle)_k$. Cauchy--Schwarz in each row gives
\[
 \|(U-J)x\|_2^2\le\|x\|^2\sum_k\|g_k-b_k\|^2.
\]
In particular $U$ maps into $\ell^2(I)$ and $\|UJ^{-1}-\mathrm{id}_{\ell^2(I)}\|<\delta$ since $J$ is unitary. Write $E=\mathrm{id}_{\ell^2(I)}-UJ^{-1}$. The partial sums $Q_m=\sum_{j=0}^m E^j$ satisfy
\[
 Q_m(\mathrm{id}-E)=(\mathrm{id}-E)Q_m=\mathrm{id}-E^{m+1}.
\]
Since $\|E\|<\delta<1$, the remainder tends to zero in operator norm. Moreover $\sum_{j\ge0}\|E^j\|\le(1-\delta)^{-1}$, so $Q_m$ converges in operator norm to a two-sided inverse $Q$ of $UJ^{-1}$. Consequently
\[
 U^{-1}=J^{-1}Q,\qquad \|U^{-1}\|\le (1-\delta)^{-1}.
\]
This gives surjectivity as well as a lower norm estimate. We will apply $U^{-1}$ to individual columns in $\ell^2(I)$ before identifying any of them with analysis data.

\section{Weight selection and reconstruction}
\begin{proof}[Proof of Theorem~\ref{main}]
Let $d_n=\sum_k|c_{kn}|$, finite by the column count. Choose
\[
 w_n=\max\left\{\eta_n,\frac{\sqrt A\,2^nd_n}{1-\delta}\right\},
 \qquad v_n=(\overline{c_{kn}}/w_n)_{k\in I}.
\]
Positivity of $\eta_n$ makes this choice valid even when $d_n=0$, in which case $v_n=0$. If $d_n>0$, then
\[
 \|v_n\|_2
 =\frac{(\sum_k|c_{kn}|^2)^{1/2}}{w_n}
 \le\frac{d_n}{w_n}
 \le\frac{1-\delta}{\sqrt A}\,2^{-n}.
\]
The first inequality follows by expanding the square of $\sum_k|c_{kn}|$. For every $a\in\ell^\infty$ and $N\ge0$ it follows that
\begin{equation}\label{tail}
 \sum_{n>N}\|a_nv_n\|_2
 \le\frac{1-\delta}{\sqrt A}\,\|a\|_\infty\sum_{n>N}2^{-n}
 =\frac{1-\delta}{\sqrt A}\,2^{-N}\|a\|_\infty .
\end{equation}
Thus $Ta=\sum_n a_nv_n$ converges absolutely in $\ell^2(I)$, and $N=0$ gives $\|T\|\le(1-\delta)/\sqrt A$.

For $x\in D_\infty$ put $a_n=w_n\langle x,f_n\rangle$. Coordinate evaluation is continuous and row $k$ is finite. Thus
\[
 (Ta)_k=\sum_{n\in F_k}\overline{c_{kn}}\langle x,f_n\rangle
 =\langle x,g_k\rangle=(Ux)_k.
\]
This identity uses no rearrangement of an infinite expansion of $x$. Applying $U^{-1}$ gives \eqref{rec} with $u_n=U^{-1}v_n$, since
\[
 \sum_n\|u_n\|\le\frac1{1-\delta}\sum_n\|v_n\|_2\le\frac1{\sqrt A}.
\]
More precisely, applying $U^{-1}$ to the remainder in \eqref{tail} gives
\begin{equation}\label{error}
 \left\|x-\sum_{n\le N}w_n\langle x,f_n\rangle u_n\right\|
 \le 2^{-N}A^{-1/2}\sup_n w_n|\langle x,f_n\rangle|
 \qquad (x\in D_\infty).
\end{equation}
At $N=0$ the partial sum is empty, giving \eqref{sup} on $D_\infty$. Outside that domain the left side is infinite.
\end{proof}

\section{The coefficient domain}
\begin{proposition}\label{compact}
For the weights of Theorem~\ref{main}, the space $D_\infty$ with norm
$\|x\|_w=\sup_n w_n|\langle x,f_n\rangle|$ is a Banach space, and the inclusion $D_\infty\hookrightarrow H$ is compact.
\end{proposition}
\begin{proof}
The coefficient map $C_w x=(w_n\langle x,f_n\rangle)_n$ is linear on $D_\infty$. Its supremum norm vanishes only at zero by \eqref{sup}. Let $(x_j)$ be Cauchy in $\|\cdot\|_w$. Then
\[
 \|x_j-x_l\|\le A^{-1/2}\|x_j-x_l\|_w,\qquad
 \|C_wx_j-C_wx_l\|_\infty=\|x_j-x_l\|_w .
\]
Completeness gives limits $x_j\to x$ in $H$ and $C_wx_j\to a$ in $\ell^\infty$. For every fixed $n$ the scalar functional has finite norm $w_n\|f_n\|$. Hence
\[
 a_n=\lim_j w_n\langle x_j,f_n\rangle=w_n\langle x,f_n\rangle .
\]
Thus $x\in D_\infty$ and the uniform limit gives $\|x_j-x\|_w\to0$.

For compactness, define $S_Nx=\sum_{n\le N} w_n\langle x,f_n\rangle u_n$. Each $S_N$ is bounded with finite-dimensional range. For the constructed weights and synthesis vectors, \eqref{error} gives the quantitative estimate
\[
 \sup_{\|x\|_w\le1}\|x-S_Nx\|\le 2^{-N}A^{-1/2}\longrightarrow0 .
\]
The inclusion is thus a norm limit of finite-rank operators.
\end{proof}

For an orthonormal basis $(e_n)$ take $w_n=\sqrt A\,2^n$ and $u_n=e_n/w_n$. Then $D_\infty$ contains the finite sequences and is dense, but the vector with coordinates $2^{-n/2}$ is outside it. At the other extreme, repeat each $e_j$ infinitely often and prescribe $\eta_n=n$. Every nonzero vector has some nonzero coordinate, and the corresponding subsequence of weighted coefficients is unbounded. In this example $D_\infty=\{0\}$. These cases explain why the domain in \eqref{rec} must be specified separately from the quantifier in \eqref{semi}.

\Needspace{5\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/supremum-bounds-for-weighted-complete-sequences}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
OpenAI Codex assisted with mathematical reasoning, literature searches, drafting and typesetting. The authors are responsible for the statements, proofs and references in this manuscript.

\end{document}